\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=.95in,vmargin=.95in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={On Subgaussian and Sidon Orthonormal Systems},pdfauthor={Mark Lewko},pdfsubject={Bounded orthonormal systems and random Sidonicity}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\ind}{\mathbf1}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}

\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\Ima}{Im}
\title{On Subgaussian and Sidon Orthonormal Systems}
\author{Mark Lewko}
\date{December 28, 2026}
\allowdisplaybreaks[1]
\begin{document}
\begin{abstract}
We answer several questions left open in the author's joint work with
Jean Bourgain. In particular, we prove that every finite uniformly bounded
subgaussian orthonormal system contains a Sidon subsystem of any prescribed
proportion less than one, with constants independent of its size. We construct a uniformly
bounded subgaussian orthonormal martingale difference sequence which is
not a finite union of Sidon systems, also answering a question of Pisier.
We give a counterexample to a randomized $\ell^1$ partition principle
and show that reverse comparison of Banach-valued averages with
Rademacher averages can fail after every finite partition. We prove that
a uniformly bounded orthonormal system is randomly Sidon if and only if
its three-fold tensor is Sidon, and construct a real unimodular example
whose square is not Sidon. This settles Pisier's question about the
optimal tensor power.
\end{abstract}
\maketitle

\section{Introduction}
In joint work with Bourgain \cite{BL}, we studied several variants of
Kaczmarz's question on the relation between moment estimates and
Sidonicity. The main issue was whether properties of Sidon sets of
characters extend to general uniformly bounded orthonormal systems.
Here we answer the remaining questions from that work and determine
the optimal tensor power in Pisier's random Sidon problem.

Let $(\Omega,\mu)$ be a probability space and let $(\phi_j)$ be an
orthonormal system in $L^2(\mu)$. The system is uniformly bounded by $M$
if $\norm{\phi_j}_\infty\leq M$ for every $j$. It is Sidon with lower
constant $\gamma>0$ if
\begin{equation}\label{sidon}
 \norm{\sum_j a_j\phi_j}_\infty\geq\gamma\sum_j|a_j|
\end{equation}
for every finitely supported scalar sequence $(a_j)$. We call the system
subgaussian, or $\psi_2(C)$, if
\begin{equation}\label{subgaussian}
 \norm{\sum_j a_j\phi_j}_{\psi_2}
 \leq C\Big(\sum_j|a_j|^2\Big)^{1/2},
 \qquad
 \norm{f}_{\psi_2}
 =\inf\{s>0:\E\exp(|f|^2/s^2)\leq2\}.
\end{equation}
Equivalently, its $L^p$ bounds have the form
$\norm{\sum_j a_j\phi_j}_p\leq KC\sqrt p\,(\sum_j|a_j|^2)^{1/2}$
for $p\geq2$ and an absolute constant $K$.
Unless stated otherwise, functions and coefficients are complex and
supremum norms are essential supremum norms. We write
$[n]=\{1,\ldots,n\}$ and use $x\lesssim y$ to mean $x\leq Ky$ for
an absolute constant $K$, with subscripts indicating any further
dependence. All unspecified constants are absolute.

For characters on a compact abelian group, the subgaussian condition is
equivalent to Sidonicity, by work of Rudin \cite{Rudin},
Pisier \cite{Pisier78}, and Rider \cite{Rider}; see also Bourgain's
Riesz-product proof \cite{Bourgain85}. We refer to \cite{BL} for the
history of these results and their relation to Kaczmarz's original
problem, which was answered negatively by Rudin, and to
\cite[Sections~9--10]{PisierSurvey} for further background.

For general orthonormal systems, \cite{BL} gives a uniformly bounded
subgaussian example which is not Sidon. Nevertheless, every finite
uniformly bounded subgaussian system contains a Sidon subsystem of
proportional size, with the proportion and lower Sidon constant depending
only on $M$ and $C$. Our first result shows that the proportion can be
taken arbitrarily close to one.

\begin{theorem}\label{thm:large}
Let $(\phi_j)_{j=1}^n$ be an orthonormal system uniformly bounded by $M$
and satisfying $\psi_2(C)$. For every $0<\varepsilon<1$, there is a set
$A\subseteq[n]$, $|A|\geq(1-\varepsilon)n$, such that
\[
 \norm{\sum_{j\in A}a_j\phi_j}_\infty
 \geq\gamma(M,C,\varepsilon)\sum_{j\in A}|a_j|.
\]
There are absolute constants $c_1,c_2>0$ for which one may take
\begin{equation}\label{largeconstant}
 \gamma(M,C,\varepsilon)
 =c_1\varepsilon\left(\frac{c_2}{MC^2}\right)^{4/\varepsilon}.
\end{equation}
\end{theorem}

The proof uses the convex hull of the range of the system.
Orthonormality and the subgaussian estimate give a lower bound for its
volume, using an entropy estimate and Pisier's regular ellipsoid theorem
\cite{Pisier89}. Vershynin's coordinate-volume theorem \cite{Vershynin}
then gives a large coordinate projection containing a cube. This cube
inclusion is precisely the Sidon inequality on the corresponding
subsystem.

Extracting a fixed proportion repeatedly gives a partition into
$O(\log(n+1))$ Sidon subsets with a common lower constant. It is natural
to ask whether the number of subsets can be bounded independently of
$n$. For characters, Drury's union theorem states that finite unions
of Sidon sets are Sidon; see \cite[Section~9]{PisierSurvey}.
This is false for general orthonormal systems. Pisier \cite{P17}
constructed a subgaussian system which is a union of two Sidon systems
but whose lower Sidon constant has the optimal order $n^{-1/2}$.
Our next result shows that a finite Sidon partition need not exist at all.

\begin{theorem}\label{thm:partition}
For every $M>1$, there is a real orthonormal $\psi_2(2M)$ sequence
uniformly bounded by $M$ which is not a finite union of Sidon systems.
It can be chosen to be a martingale difference sequence.
\end{theorem}

This also answers the question for martingale difference sequences
posed in \cite[Problem following Remark~6]{P17}. As suggested there,
the functions before normalization are signs restricted to predictable
sets. We use stopped signs on a finite tree. Every partition selects
many vertices from one branch in a single subset, while the stopping
rule bounds their sum. A lower bound for the survival probabilities
ensures that normalization preserves uniform boundedness.

The same construction answers a partition question related to Elton's
theorem \cite{Elton} and its complex version due to Pajor \cite{Pajor}.
These results extract a proportional $\ell^1$ subsystem from a lower
bound for the average of signed sums. Suppose that unit vectors
$x_1,\ldots,x_n$ in a Banach space $X$ satisfy the stronger condition
\begin{equation}\label{randompartition}
 \E_r\norm{\sum_{j=1}^n r_j\lambda_jx_j}_X
 \geq\gamma\sum_{j=1}^n|\lambda_j|
\end{equation}
for every scalar sequence $(\lambda_j)$, where the $r_j$ are independent
signs uniform on $\{-1,1\}$. The question in \cite{BL} is whether the
indices can be partitioned into $q=q(\gamma)$ subsets $A$, each satisfying
\begin{equation}\label{deterministicl1}
 \norm{\sum_{j\in A}\lambda_jx_j}_X
 \geq\beta\sum_{j\in A}|\lambda_j|
\end{equation}
with a constant $\beta=\beta(\gamma)>0$. We give a negative answer.

\begin{theorem}\label{thm:banach}
For every integer $q\geq1$ and every $\beta>0$, there are unit vectors
in a finite-dimensional $L^\infty$ space satisfying
\eqref{randompartition} with $\gamma=1/2$ over $\R$, or $\gamma=1/\pi$
over $\C$, such that every partition of the indices into $q$ subsets
contains a subset on which \eqref{deterministicl1} fails.
\end{theorem}

A related decomposition question was posed in \cite{MO} for the
Sauer--Shelah lemma. If every coordinate projection of a set of sign
vectors is exponentially large, can the coordinates be partitioned
into a bounded number of shattered sets, on each of which every sign
pattern occurs? In Section~\ref{sec:shattering} we give a negative answer
using classical shift graphs. Logarithmically many subsets can be
necessary even when the coordinate functions satisfy a uniform Sidon
inequality. The example is not orthonormal, so it does not imply
Theorem~\ref{thm:partition}; it shows that exact shattering is a stronger
requirement than Sidonicity.

Another question in \cite{BL} concerns comparison with Rademacher
averages. It was proved there \cite[Theorem~1.9]{BL}, using the
Bernoulli-process theorem of Bednorz and Lata\l a \cite{BednorzLatala},
that every uniformly bounded subgaussian system satisfies
\[
 \E\norm{\sum_j\phi_jx_j}_X
 \lesssim_{M,C}\E_r\norm{\sum_j r_jx_j}_X
\]
for all finitely supported sequences of vectors in any Banach space $X$.
For scalar coefficients, orthonormality and the subgaussian $L^4$ bound
give the reverse inequality by interpolation. We show that the reverse
inequality can fail for Banach-valued coefficients, even when the system
is unimodular, meaning $|\phi_j|=1$ almost surely. It can also fail after
every finite partition.

\begin{theorem}\label{thm:averages}
For every even $k\geq2$, there is a unimodular orthonormal $\psi_2(4)$
system of $n=k2^k$ functions and unit vectors $x_j\in\ell^\infty_{2^k}$
such that
\[
 \E\norm{\sum_j\phi_jx_j}_\infty=\sqrt k,
 \qquad
 \E_r\norm{\sum_jr_jx_j}_\infty\geq(1-e^{-2})k.
\]
There is a single infinite such system for which reverse comparison
fails with the testing vectors in $c_0$.
For every $M>1$, there is also a real orthonormal $\psi_2(2M)$ sequence
bounded by $M$ for which no finite partition restores reverse comparison,
even with all testing vectors in $c_0$.
\end{theorem}

The unimodular example uses independent blocks of signs whose sum is
zero, with an imaginary term restoring orthogonality. This system is a
union of two Sidon systems. To obtain failure after every finite
partition, we instead take independent copies of the stopped-sign
construction from Theorem~\ref{thm:partition}.

Tensor powers give another way to obtain a Sidon inequality from a
subgaussian estimate. Write
\[
 \phi_j^{\otimes k}(t_1,\ldots,t_k)=\prod_{h=1}^k\phi_j(t_h).
\]
It was proved in \cite{BL} that the five-fold tensor of every uniformly
bounded subgaussian orthonormal system is Sidon. Pisier
\cite[Theorem~1.1]{P16} improved this to the two-fold tensor, which is
optimal and answers Problem~10.2 of \cite{BL}.

We consider the analogous question under the weaker hypothesis of
random Sidonicity. A system $(\phi_j)$ is randomly Sidon, with constant
$R<\infty$, if
\begin{equation}\label{randomsidon}
 \sum_j|a_j|\leq R\E_r\norm{\sum_jr_ja_j\phi_j}_\infty
\end{equation}
for every finitely supported scalar sequence $(a_j)$. This is the
Rademacher-Sidon property of \cite{BL}; for uniformly bounded systems
it is equivalent to the Gaussian definition used in \cite{P16}.
Every uniformly bounded subgaussian orthonormal system is randomly
Sidon \cite{BL}. In the character setting, Rider's theorem \cite{Rider}
identifies random Sidonicity with Sidonicity, and tensor powers preserve
the supremum norm of a character sum.

Pisier \cite[Theorem~2.7 and Remark~2.8]{P16} proved that random
Sidonicity is equivalent to Sidonicity of the four-fold tensor and asked
whether the square suffices. The square and cube questions also appear
in \cite[Remark~10.5]{PisierSurvey}. We prove that the cube suffices and
that the square can fail.

\begin{theorem}\label{thm:cube}
Let $(\phi_j)$ be an orthonormal system uniformly bounded by $M$ and
satisfying \eqref{randomsidon}. Then
\begin{equation}\label{cubeconstant}
 \sum_j|a_j|\leq KMR^2\log(2+R^2M^3)
 \norm{\sum_j a_j\phi_j^{\otimes3}}_\infty,
\end{equation}
where $K$ is an absolute constant. Consequently a uniformly bounded
orthonormal system is randomly Sidon if and only if its $k$-fold tensor
is Sidon, for any fixed $k\geq3$.
\end{theorem}

\begin{theorem}\label{thm:square}
There is a real unimodular orthonormal system which is randomly Sidon
but whose two-fold tensor is not Sidon. It can be chosen with
random-Sidon constant at most $4\pi/3$ and with
\[
 \sum_j|a_j|\leq\pi\norm{\sum_j a_j\phi_j^{\otimes k}}_\infty
 \qquad(k\geq3).
\]
For real coefficients the constants improve to $8/3$ and $2$, respectively.
\end{theorem}

For Theorem~\ref{thm:cube}, we construct a dual family and use a Riesz
product in two variables. Orthogonality in the third variable isolates
the desired linear term, and a polynomial estimate controls the
remaining terms. The counterexample in Theorem~\ref{thm:square} comes
from a large subset of the sign cube with small Walsh coefficients.
Its coordinatewise products fill the sign cube, while its products
with Walsh characters still have small sums. The note added to \cite{BL}
proposed reverse comparison of
averages as a way to approach these tensor questions; Theorem~\ref{thm:averages}
shows why a different argument is needed.

Theorems~\ref{thm:large}, \ref{thm:partition}, \ref{thm:banach}, and
\ref{thm:averages} answer Problems~10.1, 10.4, 10.5, and~10.3 of \cite{BL},
respectively. Together with Pisier's solution of Problem~10.2, they
settle all five questions in Section~10 of that paper.
Theorems~\ref{thm:cube} and \ref{thm:square} settle the additional
random-Sidon tensor question in the note added.

We use one elementary observation to pass from real to complex
coefficients. For real-valued functions, a lower Sidon inequality for
real coefficients extends to complex coefficients with loss at most
$\pi/2$. Indeed, averaging over $\theta$ shows that some angle satisfies
\[
 \sum_j|\Rea(e^{i\theta}a_j)|\geq\frac2\pi\sum_j|a_j|,
\]
and we then take the real part of the function sum. The same observation
applies to randomized inequalities. We refer to it as the common-angle
argument.

\medskip
\begin{samepage}
\noindent\textbf{Acknowledgments and AI usage.}
The author thanks Vaios Laschos for sharing his independent counterexample
to the strong Elton partition question and the simpler stopped-sign
construction used here. This paper was developed in conversations with
OpenAI's ChatGPT, which contributed substantially to the mathematical
arguments, their checking, and the preparation and revision of the
manuscript. Anthropic's Claude was used to check the manuscript
and to revise its exposition.\par
\end{samepage}

\section{Sidon subsystems of almost full size}\label{sec:large}
We prove Theorem~\ref{thm:large}. We write $|K|$ for the Lebesgue volume
of a body in its ambient space, $B_2^d$ for the Euclidean unit ball, and
$B_\infty^d=[-1,1]^d$. For a coordinate set $J$, $P_J$ denotes the
coordinate projection and $B_\infty^J=[-1,1]^J$.

The volume argument uses the subgaussian condition in the
exponential-moment form
\begin{equation}\label{g:eq:mgf}
 \E e^{tu\cdot X}
 \leq e^{L^2t^2\norm{u}_2^2/2}
 \quad(t\in\R,\ u\in\R^d)
\end{equation}
for a random vector $X$ in $\R^d$. Such a vector has mean zero. It is
isotropic if $\E XX^{\mathsf T}=I_d$. Orthogonal projections preserve
both properties, with the same $L$. The first lemma converts the Orlicz
condition to this form.

\begin{lemma}\label{g:lem:orlicz}
If $Y$ is a symmetric real random variable with
$\norm{Y}_{\psi_2}\leq D$, then
\[
 \E e^{tY}\leq e^{D^2t^2/2}\quad(t\in\R).
\]
\end{lemma}
\begin{proof}
For every $s>D$, expanding the defining bound
$\E\exp(Y^2/s^2)\leq2$ gives
\[
 \sum_{m\geq1}\frac{\E Y^{2m}}{s^{2m}m!}\leq1.
\]
Each term is therefore at most one. Letting $s$ decrease to $D$, we
obtain $\E Y^{2m}\leq D^{2m}m!$ for integers $m\geq1$. Symmetry and
monotone convergence give
\[
 \E e^{tY}=\E\cosh(tY)
 \leq 1+\sum_{m\geq1}\frac{D^{2m}t^{2m}m!}{(2m)!}
 \leq e^{D^2t^2/2},
\]
using $(2m)!\geq2^m(m!)^2$.
\end{proof}

\begin{lemma}\label{g:lem:entropy}
Let $Y$ be an isotropic random vector in $\R^j$ satisfying
\eqref{g:eq:mgf}. If its support is covered by $q$ translates of
$RB_2^j$, then
\begin{equation}\label{g:eq:entropy}
 j\leq R^2+2L^2\log q.
\end{equation}
\end{lemma}
\begin{proof}
For an event $D$ of probability $p>0$, set $m_D=\E(Y\mid D)$.
If $m_D\neq0$, apply conditional Jensen with
$u=m_D/\norm{m_D}_2$ to obtain, for $t>0$,
\[
 p e^{t\norm{m_D}_2}
 \leq\E[\ind_D e^{tu\cdot Y}]
 \leq e^{L^2t^2/2}.
\]
Choosing $t=\norm{m_D}_2/L^2$ yields
\begin{equation}\label{g:eq:conditionalmean}
 \norm{m_D}_2^2\leq2L^2\log(1/p).
\end{equation}
The same bound is immediate when $m_D=0$.

Assign each point of the support to the first covering ball containing
it. This gives a measurable partition with at most $q$ positive-probability
cells $D_\ell$, of probabilities $p_\ell$, centers $z_\ell$, and conditional
means $m_\ell$. Conditional means minimize mean square distance, so
\[
 \sum_\ell\E[\ind_{D_\ell}\norm{Y-m_\ell}_2^2]
 \leq\sum_\ell\E[\ind_{D_\ell}\norm{Y-z_\ell}_2^2]
 \leq R^2.
\]
The orthogonal decomposition of the second moment, followed by
\eqref{g:eq:conditionalmean}, now gives
\[
 j=\E\norm{Y}_2^2
 \leq R^2+\sum_\ell p_\ell\norm{m_\ell}_2^2
 \leq R^2+2L^2\sum_\ell p_\ell\log(1/p_\ell)
 \leq R^2+2L^2\log q.
\]
\end{proof}

For convex bodies $K,T$, let $N(K,T)$ be the smallest number of
translates of $T$ covering $K$. We use the following special case of
Pisier's regular ellipsoid theorem \cite{Pisier89}: there is a universal
$a\geq1$ such that every origin-symmetric convex body $K\subset\R^d$
admits an origin-centered ellipsoid $\mathcal E$ satisfying
\begin{equation}\label{g:eq:pisier}
 \max\{N(K,t\mathcal E),N(\mathcal E,tK)\}
 \leq \exp(ad/t)\qquad(t\geq a).
\end{equation}
This is the case $\alpha=1$ of the formulation in
\cite[Theorem~1, arXiv version]{Vritsiou}. The estimate is only asserted
for $t\geq a$, and the argument below does not use it at $t=1$.

The next proposition is the volume bound. It assumes no density,
independence of coordinates, or log-concavity of the law.

\begin{proposition}\label{g:prop:volume}
There is a universal constant $v_0>0$ such that, if an origin-symmetric
convex body $K\subset\R^d$ supports an isotropic random vector $X$
satisfying \eqref{g:eq:mgf}, then
\begin{equation}\label{g:eq:volume}
 |K|^{1/d}\geq v_0 L^{-2}.
\end{equation}
\end{proposition}
\begin{proof}
Isotropy and \eqref{g:eq:mgf} imply $L\geq1$. Choose $\mathcal E$ as
in \eqref{g:eq:pisier}, and order its semiaxes by
$0<s_1\leq\cdots\leq s_d$. For $1\leq j\leq d$, let $F_j$ be the
span of the $j$ shortest principal axes. Projecting a covering of $K$
by translates of $t\mathcal E$ gives a covering of $P_{F_j}K$ by at
most $\exp(ad/t)$ balls of radius $t s_j$, because
\[
 P_{F_j}\mathcal E\subseteq s_j(B_2^d\cap F_j).
\]
Lemma~\ref{g:lem:entropy}, applied to the isotropic vector $P_{F_j}X$,
therefore implies
\[
 j\leq t^2s_j^2+2L^2ad/t\qquad(t\geq a).
\]
Set $t=4aL^2d/j$, which is in the permitted range. It follows that
\begin{equation}\label{g:eq:axes}
 s_j\geq\frac{j^{3/2}}{4\sqrt2\,aL^2d}.
\end{equation}
Consequently,
\[
 |\mathcal E|^{1/d}
 =|B_2^d|^{1/d}\Big(\prod_{j=1}^d s_j\Big)^{1/d}
 \geq\frac{2}{\sqrt d}\,
       \frac{(d!)^{3/(2d)}}{4\sqrt2\,aL^2d}
 \geq\frac{e^{-3/2}}{2\sqrt2\,aL^2}.
\]
Here $[-1/\sqrt d,1/\sqrt d]^d\subseteq B_2^d$ and
$d!\geq(d/e)^d$ suffice. Finally, \eqref{g:eq:pisier} at $t=a$ gives
$N(\mathcal E,aK)\leq e^d$. Comparing volumes of a covering yields
\[
 |\mathcal E|\leq e^d a^d|K|.
\]
Thus \eqref{g:eq:volume} holds, for example, with
$v_0=e^{-5/2}/(2\sqrt2\,a^2)$.
\end{proof}

We also use the case $p=\infty$ of \cite[Theorem~4.1]{Vershynin}, in
the following form.

\begin{theorem}[Vershynin, specialized form]\label{g:thm:vershynin}
There is a universal $b>0$ such that, for every origin-symmetric convex
body $K\subseteq HB_\infty^d$ and integer $1\leq k<d$, some coordinate
set $J\subseteq[d]$ of size at least $d-k$ satisfies
\begin{equation}\label{g:eq:cube}
 P_JK\supseteq rB_\infty^J,\qquad
 r=bH\frac{k}{d}
   \left(\frac{|K|}{(2H)^d}\right)^{1/k}.
\end{equation}
\end{theorem}

The theorem in \cite{Vershynin} is stated in terms of the combinatorial
dimension and the normalized volume $|K\cap B_\infty^d|/|B_\infty^d|$.
To obtain the form above, apply it to $K/H\subseteq B_\infty^d$, whose
normalized volume is $|K|/(2H)^d$. It gives a set $J$ of at least $d-k$
coordinates which is $t$-shattered by $K/H$, where
$t=c(k/d)(|K|/(2H)^d)^{1/k}$ and $c$ is absolute. Since $P_J(K/H)$ is
convex, it then contains a translate of a cube of side $t$, that is, of
radius $t/2$. If $z+rB_\infty^J$ is contained in an origin-symmetric
convex body, then so is $-z+rB_\infty^J$, and averaging these two
inclusions centers the cube. The factor $1/2$ is absorbed in $b$. These
implications are also stated in Definition~2.5 and the discussion
following it in \cite{Vershynin}.

Combining Proposition~\ref{g:prop:volume} with \eqref{g:eq:cube}, we obtain
\begin{equation}\label{g:eq:combined}
 r\geq bH\frac{k}{d}
       \left(\frac{v_0}{2HL^2}\right)^{d/k}
\end{equation}
whenever $K\subseteq HB_\infty^d$ supports the random vector in
Proposition~\ref{g:prop:volume}.

We first indicate the argument for a real system and real coefficients.
Take $K$ to be the closed symmetric convex hull of the essential range of
$(\phi_1,\ldots,\phi_n)$. Multiplying the vector by an independent
symmetric sign makes its law symmetric without changing $K$ or its second
moments, and Lemma~\ref{g:lem:orlicz} gives \eqref{g:eq:mgf} with
$L=C$. Let $h_K$ be the support function of $K$. For real $a$
supported on the set $J$ of Theorem~\ref{g:thm:vershynin},
\[
 \norm{\sum_{j\in J}a_j\phi_j}_\infty
 =h_K(a)=h_{P_JK}(a)\geq r\norm{a}_1.
\]
Choosing $k$ proportional to $\varepsilon n$ proves the theorem in this
case. The complex case requires in addition a passage to real
coordinates, and we give all details for it.

\begin{proof}[Proof of Theorem~\ref{thm:large}]
First suppose that $\varepsilon n\geq2$. Adjoin an independent angle
$\theta$ uniform on $[0,2\pi]$, and define $2n$ real random variables
\[
 U_j=\sqrt2\,\Rea(e^{i\theta}\phi_j),\qquad
 V_j=\sqrt2\,\Ima(e^{i\theta}\phi_j),\qquad 1\leq j\leq n.
\]
The vector $X=(U_1,V_1,\ldots,U_n,V_n)$ is symmetric and mean-zero.
Integration in $\theta$, followed by complex orthonormality, gives
\[
 \E U_jU_\ell=\E V_jV_\ell=\delta_{j\ell},\qquad
 \E U_jV_\ell=0.
\]
Thus $X$ is isotropic in $\R^{2n}$. Each coordinate is bounded by
$H=\sqrt2M$. For real coefficient vectors $\alpha,\beta$, put
$a_j=\alpha_j-i\beta_j$. Then
\begin{equation}\label{g:eq:realification}
 \sum_j(\alpha_jU_j+\beta_jV_j)
 =\sqrt2\,\Rea\left(e^{i\theta}\sum_ja_j\phi_j\right).
\end{equation}
It follows that the real system $(U_j,V_j)$ has $\psi_2$ constant at most
$\sqrt2C$. Since every linear form in $X$ is symmetric,
Lemma~\ref{g:lem:orlicz} gives \eqref{g:eq:mgf} with $L=\sqrt2C$.

Let $K$ be the closed convex hull of the support of the law of $X$.
It is compact, origin-symmetric, and contained in $HB_\infty^{2n}$.
Isotropy implies that it has nonempty interior. Set
\[
 d=2n,\qquad k=\lfloor\varepsilon n\rfloor.
\]
Then $1\leq k<d$, $k/d\geq\varepsilon/4$, and
$d/k\leq4/\varepsilon$. Choose $J$ from
Theorem~\ref{g:thm:vershynin}; by \eqref{g:eq:combined},
\[
 P_JK\supseteq rB_\infty^J,\qquad
 r\geq bH\frac{k}{2n}
 \left(\frac{v_0}{4\sqrt2\,MC^2}\right)^{2n/k}.
\]
Retain an original index $j$ if both of its real coordinates $U_j,V_j$
belong to $J$, and call the resulting set $A$. At most $k$ coordinates
were omitted, so at most $k$ original indices are lost. Therefore
\[
 |A|\geq n-k\geq(1-\varepsilon)n.
\]

For complex coefficients $a_j=\alpha_j-i\beta_j$ supported on $A$,
the identity \eqref{g:eq:realification} and the cube inclusion give
\begin{align*}
 \sqrt2\norm{\sum_{j\in A}a_j\phi_j}_\infty
 &=\norm{\sum_{j\in A}(\alpha_jU_j+\beta_jV_j)}_{L^\infty(\Omega\times[0,2\pi])}
 \\
 &\geq r\sum_{j\in A}(|\alpha_j|+|\beta_j|)
 \geq r\sum_{j\in A}|a_j|.
\end{align*}
The equality follows by taking the essential supremum in the
independent angle. The first inequality is the support-function form of
the cube inclusion, as in the real case. Since $H/\sqrt2=M\geq1$, and
the base below is smaller than one, we have proved
\[
 \frac{r}{\sqrt2}\geq\frac{b\varepsilon}{4}
 \left(\frac{v_0}{4\sqrt2\,MC^2}\right)^{4/\varepsilon}.
\]

If $\varepsilon n<2$, take $A=[n]$. Orthonormality gives
\[
 \norm{\sum_ja_j\phi_j}_\infty
 \geq\norm{\sum_ja_j\phi_j}_2
 =\norm{a}_2\geq n^{-1/2}\norm{a}_1
 >\sqrt{\varepsilon/2}\,\norm{a}_1.
\]
Choose, for example,
\[
 c_1=\min\{b/4,1/2\},\qquad
 c_2=\min\{v_0/(4\sqrt2),1/2\}.
\]
Then the right side of \eqref{largeconstant} is at most both of the
lower constants obtained above. This proves the theorem.
\end{proof}

\section{A subgaussian system with no finite Sidon partition}\label{sec:tree}
We give the stopped-sign construction in a form which proves both
Theorems~\ref{thm:partition} and \ref{thm:banach}. The unnormalized
functions give the Banach-space counterexample. A lower bound for their
$L^2$ norms then permits normalization to an orthonormal system.

\begin{lemma}\label{t:thm:finite}
Let $q,D,H$ be positive integers with $H^2>D$, and put
$\delta=1-D/H^2$. There is a finite family of real functions
$(f_v)_{v\in V}$ on a finite uniform probability space such that
\[
 \norm{f_v}_\infty=1,\qquad
 p_v:=\E f_v^2\geq\delta.
\]
In a suitable ordering, the functions $f_v$ form a martingale difference
sequence. The normalized functions $\phi_v=f_v/\sqrt{p_v}$ are orthonormal,
bounded by $\delta^{-1/2}$, and satisfy
\begin{equation}\label{t:eq:mgf}
 \E\exp\left(t\sum_v b_v\phi_v\right)
 \leq\exp\left(\frac{t^2}{2\delta}\sum_v b_v^2\right)
 \quad(t\in\R,\ b_v\in\R).
\end{equation}
For every partition $V=A_1\cup\cdots\cup A_q$, some $A_j$ contains
a subset $B$ with
\begin{equation}\label{t:eq:failure}
 D/q\leq|B|\leq D,\qquad
 \norm{\sum_{v\in B}f_v}_\infty\leq H.
\end{equation}
The family has $|V|=\sum_{d=0}^{D-1}q^d$ members.
\end{lemma}

\begin{proof}
Let $V$ be the set of words of length less than $D$ over $[q]$.
The empty word is the root of the corresponding tree; appending $j$
to $v$ gives the child $vj$. On $\{-1,1\}^V$ with uniform measure, let $r_v$
be the independent coordinate signs. Define states $S_v\in\mathbb Z^q$
recursively by
\begin{equation}\label{t:eq:update}
 S_\varnothing=0,\qquad
 E_v=\{\norm{S_v}_\infty<H\},\qquad
 f_v=r_v\ind_{E_v},\qquad
 S_{vj}=S_v+f_v e_j .
\end{equation}
Here $e_j$ is the $j$th coordinate vector of $\R^q$.
The words of length $D$ carry states but no functions. All states
and functions are defined before a partition of $V$ is chosen.

For each fixed vertex, the state depends only on signs at its strict
ancestors. Ordering the vertices by increasing length therefore makes
$(f_v)$ a martingale difference sequence. In particular, the functions
are centered and pairwise orthogonal. For a child $vj$, conditional
expectation in the fresh sign $r_v$ gives
\[
 \E\norm{S_{vj}}_2^2=\E\norm{S_v}_2^2+p_v.
\]
Hence $\E\norm{S_v}_2^2\leq |v|$. If $E_v$ fails, then
$\norm{S_v}_2^2\geq H^2$, and consequently
\[
 p_v\geq1-\frac{|v|}{H^2}\geq\delta.
\]
Thus $\phi_v=f_v/\sqrt{p_v}$ are orthonormal and have the claimed
uniform bound. If $\mathcal F_{v^-}$ denotes all preceding signs
in the chosen ordering, then
\[
 \E(e^{t b_v\phi_v}\mid\mathcal F_{v^-})
 =\ind_{E_v^c}+\ind_{E_v}\cosh(t b_v/\sqrt{p_v})
 \leq \exp(t^2b_v^2/(2\delta)).
\]
Iteration proves \eqref{t:eq:mgf}.

Pointwise, every state satisfies $\norm{S_v}_\infty\leq H$.
Indeed its coordinates are integers. While the maximum is less than
$H$, an increment of size one cannot exceed $H$; once the maximum
equals $H$, all later increments on that branch vanish.

Now fix a partition and write $c(v)=j$ when $v\in A_j$.
Starting with $v_0=\varnothing$, define
$v_{d+1}=v_dc(v_d)$ for $0\leq d<D$.
For each $j$ put $B_j=\{v_d:c(v_d)=j,\ 0\leq d<D\}\subseteq A_j$.
The recursion shows that the $j$th coordinate of the final state is
\[
       (S_{v_D})_j=\sum_{v\in B_j}f_v
\]
at every point of the probability space. Some $B_j$ has at least $D/q$
members, and its sum has supremum norm at most $H$.
This proves \eqref{t:eq:failure}. The selected vertices depend only
on the partition, so the same subset is used at every point.
\end{proof}

We pass from exponential-moment bounds to $\psi_2$ bounds by the
following lemma, which is used again in Section~\ref{sec:averages}.

\begin{lemma}\label{t:lem:psi2}
Let $X_1,X_2$ be real random variables and let $\sigma_1,\sigma_2>0$.
Suppose that
\[
 \E e^{tX_i}\leq e^{\sigma_i^2t^2/2}\quad(t\in\R,\ i=1,2).
\]
Then
\[
 \norm{X_1+iX_2}_{\psi_2}\leq2(\sigma_1^2+\sigma_2^2)^{1/2}.
\]
If one of $X_1,X_2$ vanishes, the bound holds with the corresponding
$\sigma_i$ replaced by zero.
\end{lemma}
\begin{proof}
Let $g$ be a standard Gaussian independent of $X_1,X_2$. Since
$\E_ge^{\lambda g}=e^{\lambda^2/2}$, Tonelli's theorem and the
hypothesis give
\[
 \E\exp\left(\frac{X_i^2}{4\sigma_i^2}\right)
 =\E_g\E\exp\left(\frac{gX_i}{\sqrt2\sigma_i}\right)
 \leq\E_g e^{g^2/4}=\sqrt2.
\]
Put $\sigma^2=\sigma_1^2+\sigma_2^2$. H\"older's inequality with
exponents $\sigma^2/\sigma_1^2$ and $\sigma^2/\sigma_2^2$ gives
\[
 \E\exp\left(\frac{X_1^2+X_2^2}{4\sigma^2}\right)
 \leq\prod_{i=1,2}
 \left(\E\exp\left(\frac{X_i^2}{4\sigma_i^2}\right)\right)^{\sigma_i^2/\sigma^2}
 \leq\sqrt2<2.
\]
If one of the variables vanishes, the first display for the other one
suffices.
\end{proof}

For complex coefficients $a_v$, apply the lemma to the real and
imaginary parts of $\sum_va_v\phi_v$. By \eqref{t:eq:mgf}, we may take
$\sigma_1^2=\norm{\Rea a}_2^2/\delta$ and
$\sigma_2^2=\norm{\Ima a}_2^2/\delta$, a vanishing part being covered by
the last assertion of the lemma. This gives
\begin{equation}\label{t:eq:orlicz}
 \norm{\sum_v a_v\phi_v}_{\psi_2}
 \leq 2\delta^{-1/2}\norm a_2.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:partition}]
Fix $M>1$. For each positive integer $m$, apply
Lemma~\ref{t:thm:finite} with
\[
 q=m,\qquad D=m^4,\qquad
 H=\left\lceil\frac{m^2}{\sqrt{1-M^{-2}}}\right\rceil .
\]
Then $\delta\geq M^{-2}$, so the normalized functions are bounded by $M$.
Place the resulting finite systems on independent factors of a countable
product probability space and concatenate them. Centering and
independence give orthonormality. Each finite system is a martingale
difference sequence in a suitable ordering, and hence so is their
concatenation. Multiplying the bounds \eqref{t:eq:mgf}, and then
applying Lemma~\ref{t:lem:psi2} as for \eqref{t:eq:orlicz}, gives
\[
 \E e^{t\sum b_v\phi_v}
       \leq e^{M^2t^2\norm b_2^2/2},
 \qquad
 \norm{\sum a_v\phi_v}_{\psi_2}\leq2M\norm a_2
\]
for finitely supported real $(b_v)$ and complex $(a_v)$.

Suppose the sequence had a partition into $q_0$ Sidon systems, and let
$\beta>0$ be the minimum of their lower constants. Restrict the
partition to the $m$th finite system, with $m\geq q_0$, and allow
empty additional subsets. Lemma~\ref{t:thm:finite} gives a set $B$,
contained in one subset of the partition, with $|B|\geq D/m$ and
$\norm{\sum_{v\in B}f_v}_\infty\leq H$. Taking $a_v=\sqrt{p_v}$ on $B$
and zero elsewhere, so that $\sum_va_v\phi_v=\sum_{v\in B}f_v$ and
$\sum_v|a_v|\geq|B|/M$, we obtain
\[
 \frac{\norm{\sum a_v\phi_v}_\infty}{\sum |a_v|}
 \leq\frac{MH}{|B|}
 \leq\frac{MmH}{D}\longrightarrow0
 \quad(m\longrightarrow\infty).
\]
This contradicts $\beta>0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:banach}]
Use the unnormalized functions $x_v=f_v$ as unit vectors in the
supremum norm. For fixed real coefficients $\lambda_v$ and external
independent signs $\epsilon_v$, evaluate at the internal sign vector
$r_v=\epsilon_v\operatorname{sign}(\lambda_v)$, with sign zero defined
to be one. The value of the sum is
\[
       \sum_v\epsilon_v\lambda_v f_v(r)
       =\sum_v|\lambda_v|\ind_{E_v}(r).
\]
The internal vector $r$ is uniform as $\epsilon$ varies. Consequently
\begin{equation}\label{t:eq:randomlower}
 \E_\epsilon\norm{\sum_v\epsilon_v\lambda_v f_v}_\infty
 \geq\sum_v|\lambda_v|p_v\geq\delta\sum_v|\lambda_v|.
\end{equation}
For complex coefficients choose one angle $\theta$ such that
$\sum_v|\Rea(e^{i\theta}\lambda_v)|
\geq(2/\pi)\sum_v|\lambda_v|$, and apply the real inequality.
This gives complex lower constant $2\delta/\pi$.

Now take $H=\lceil\sqrt{2D}\rceil$, so that $\delta\geq1/2$, and choose
$D$ so large that $qH/D<\beta$. For every partition into $q$ subsets,
\eqref{t:eq:failure} gives a set $B$, contained in one subset of the
partition, with
\[
 \norm{\sum_{v\in B}f_v}_\infty\leq H\leq\frac{qH}{D}|B|<\beta|B|.
\]
Thus \eqref{deterministicl1} fails on that subset, already for the
coefficients $\lambda_v=\ind_B(v)$.
\end{proof}

\section{A decomposition question for the Sauer--Shelah lemma}\label{sec:shattering}
We consider the decomposition question posed in \cite{MO}. For
$S\subseteq\{-1,1\}^n$, write $P_A(S)$ for its projection onto a
coordinate set $A$. The set $A$ is \emph{shattered} if
$P_A(S)=\{-1,1\}^A$. Suppose that, for some fixed $c>0$,
\begin{equation}\label{mo:hypothesis}
 |P_A(S)|>2^{c|A|}\qquad(\varnothing\neq A\subseteq[n]).
\end{equation}
The question asks whether the coordinates can be partitioned into a
number of shattered sets depending only on $c$.

\begin{theorem}\label{thm:shattering}
For arbitrarily large $n$, there is a set $S\subseteq\{-1,1\}^n$ such that
\[
 |P_A(S)|\geq2^{|A|/4}\qquad(A\subseteq[n]),
\]
but every partition of $[n]$ into shattered sets has at least
$\tfrac12\log_2 n$ subsets. Moreover, the coordinate functions on $S$
satisfy the real Sidon inequality with lower constant $1/4$.
\end{theorem}

This gives a negative answer with $c=1/5$. Recall first why
\eqref{mo:hypothesis} gives a logarithmic upper bound. If the largest
shattered subset of a coordinate set $A$ has size $d$, the Sauer--Shelah
lemma \cite{Sauer,Shelah} gives
\[
 |P_A(S)|\leq\sum_{j=0}^d\binom{|A|}{j}.
\]
Comparing this with $2^{c|A|}$ shows that $d\geq\eta(c)|A|$ for some
$\eta(c)>0$. Extracting such a subset from the remaining coordinates
at each step gives $O_c(\log(n+1))$ disjoint shattered subsets.
We show that this order cannot be improved.

For an integer $m\geq3$, define a graph with vertex set
\[
 V_m=\{(i,j):1\leq i<j\leq m\},
\]
joining $(i,j)$ to $(j,k)$ whenever $i<j<k$. This is the shift graph
of Erd\H os and Hajnal \cite{ErdosHajnal}. A vertex subset is independent
if it contains no joined pair. We use two elementary properties of this
graph, and include their short proofs.

\begin{lemma}\label{mo:shift}
For every choice of nonnegative vertex weights $w_v$, there is an
independent set $I\subseteq V_m$ such that
\begin{equation}\label{mo:weighted}
 \sum_{v\in I}w_v\geq\frac14\sum_{v\in V_m}w_v.
\end{equation}
Every partition of $V_m$ into independent sets has at least
$\lceil\log_2 m\rceil$ subsets.
\end{lemma}
\begin{proof}
Choose a random subset $U\subseteq[m]$ by including each integer
independently with probability $1/2$, and put
\[
 I_U=\{(i,j)\in V_m:i\in U,\ j\notin U\}.
\]
The set $I_U$ is independent: the two conditions on the middle index
$j$ exclude simultaneous membership of $(i,j)$ and $(j,k)$.
Each vertex belongs to $I_U$ with probability $1/4$. Taking expectations
of the weighted sum proves \eqref{mo:weighted}.

Now suppose that $V_m$ is partitioned into $q$ independent sets, and let
$b(i,j)\in[q]$ be the index of the subset containing $(i,j)$. For each
$i\in[m]$, define
\[
 C_i=\{b(i,j):j>i\}\subseteq[q].
\]
If $i<j$, then $b(i,j)\in C_i$, whereas $b(i,j)\notin C_j$:
every vertex $(j,k)$ is joined to $(i,j)$. Thus the $m$ sets $C_i$
are distinct, so $m\leq2^q$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:shattering}]
Set $n=|V_m|=\binom m2$ and identify the coordinates with $V_m$.
For every independent set $I\subseteq V_m$, let
$x^I\in\{-1,1\}^{V_m}$ be given by
\[
 x^I_v=2\ind_I(v)-1,
 \qquad
 S=\{x^I:I\subseteq V_m\text{ is independent}\}.
\]
A coordinate set $B$ is shattered by $S$ if and only if it is independent.
Indeed, if $B$ is independent then every subset $J\subseteq B$ is
independent, and the points $x^J$ realize all sign patterns on $B$.
If $B$ contains a joined pair, the pattern which is $+1$ on both vertices
cannot occur.

For any $A\subseteq V_m$, apply \eqref{mo:weighted} with weights
$\ind_A(v)$ and then intersect the resulting independent set with $A$.
This gives an independent subset $B\subseteq A$ with $|B|\geq|A|/4$.
The points $x^J$, $J\subseteq B$, have distinct projections onto $A$;
hence
\[
 |P_A(S)|\geq2^{|B|}\geq2^{|A|/4}.
\]
On the other hand, a partition into shattered sets is a partition into
independent sets. Lemma~\ref{mo:shift} therefore requires at least
$\lceil\log_2m\rceil>\tfrac12\log_2n$ subsets.

It remains to verify the Sidon assertion. Give $S$ the uniform probability
measure, and let $f_v(x)=x_v$ be its coordinate functions. For real
coefficients $a_v$, put
\[
 P=\sum_{a_v>0}a_v,\qquad N=\sum_{a_v<0}|a_v|,
 \qquad T=P-N.
\]
Suppose first that $P\geq N$. By \eqref{mo:weighted}, there is an
independent set $I$ consisting of negative-coefficient indices with
$\sum_{v\in I}|a_v|\geq N/4$. At its associated point,
\[
 \left|\sum_v a_v f_v(x^I)\right|
 =T+2\sum_{v\in I}|a_v|
 \geq P-\frac N2\geq\frac{P+N}{4}.
\]
If $P\leq N$, choose instead an independent set of positive-coefficient
indices of weight at least $P/4$. The same computation gives
$N-P/2\geq(P+N)/4$. Thus
\[
 \norm{\sum_v a_v f_v}_\infty\geq\frac14\sum_v|a_v|.
\]
\end{proof}

The common-angle argument extends the last inequality to complex
coefficients with lower constant $1/(2\pi)$. The example separates two
conditions. Exact shattering requires every vertex of the cube
to occur in the projected range. The real Sidon inequality only requires
a smaller cube to lie in the symmetric convex hull of that projection.
In the proof of Theorem~\ref{thm:large}, it is this latter convex condition
which the coordinate-volume theorem supplies. Here it holds uniformly
on all coordinates, even though a partition into exactly shattered sets
requires logarithmically many subsets.

The original question \cite{MO} also notes a similarity with the
Rado--Horn theorem \cite{Horn}, which says that a finite indexed family
of vectors can be partitioned into $q$ linearly independent subfamilies
if and only if every subfamily $A$ has rank at least $|A|/q$.
Theorem~\ref{thm:shattering} shows that replacing linear independence by
Boolean shattering does not give a corresponding partition theorem.
This does not settle the quantitative Sidon-partition question of
Section~\ref{sec:questions}, where orthonormality and a fixed lower Sidon
constant are required.

\section{Failure of comparison of averages}\label{sec:averages}
We prove Theorem~\ref{thm:averages}. A uniform balanced sign vector has one
missing covariance direction. Restoring this direction with an independent
sign gives an orthonormal system whose full sum remains small at every point.

\subsection{Balanced signs}

Let $k\geq2$ be even, and let
$\varepsilon=(\varepsilon_1,\ldots,\varepsilon_k)$ be uniform on
\[
 \mathcal S_k=\{v\in\{-1,1\}^k:\textstyle\sum_{j=1}^k v_j=0\}.
\]
By symmetry, $\E\varepsilon_j=0$, $\E\varepsilon_j^2=1$, and, for $i\ne j$,
\begin{equation}\label{a:eq:cov}
 \E\varepsilon_i\varepsilon_j=-\frac1{k-1}.
\end{equation}
Indeed all off-diagonal covariances are equal, and expanding
$\E(\sum_j\varepsilon_j)^2=0$ gives \eqref{a:eq:cov}.

\begin{lemma}\label{a:lem:balanced}
For all $u\in\R^k$ and $t\in\R$, writing $\bar u=k^{-1}\sum_j u_j$,
\begin{equation}\label{a:eq:balancedmgf}
 \E\exp\Big(t\sum_j u_j\varepsilon_j\Big)
 \leq\exp\Big(t^2\sum_j(u_j-\bar u)^2\Big).
\end{equation}
\end{lemma}
\begin{proof}
Choose a uniform permutation $\pi$ of $[k]$ and independent symmetric
signs $\delta_1,\ldots,\delta_{k/2}$, independent of $\pi$, and set
\[
 \varepsilon_{\pi(2s-1)}=\delta_s,\qquad
 \varepsilon_{\pi(2s)}=-\delta_s.
\]
The resulting vector is supported on $\mathcal S_k$ and has a
permutation-invariant law; hence it is uniform on $\mathcal S_k$.
Conditionally on $\pi$, using $\cosh v\leq e^{v^2/2}$,
\begin{align*}
 \E_\delta\exp\Big(t\sum_j u_j\varepsilon_j\Big)
 &=\prod_{s=1}^{k/2}\cosh\big(t(u_{\pi(2s-1)}-u_{\pi(2s)})\big)\\
 &\leq\exp\Big(\frac{t^2}{2}\sum_{s=1}^{k/2}
       (u_{\pi(2s-1)}-u_{\pi(2s)})^2\Big)\\
 &\leq\exp\Big(t^2\sum_j(u_j-\bar u)^2\Big).
\end{align*}
The last step uses $(v-w)^2\leq2v^2+2w^2$ after subtracting $\bar u$.
The bound is independent of $\pi$, proving the assertion.
\end{proof}

Let $\sigma$ be a symmetric sign independent of $\varepsilon$, and put
\begin{equation}\label{a:eq:construction}
 \alpha_k=\sqrt{\frac{k-1}{k}},\qquad
 \phi_j=\alpha_k\varepsilon_j+\frac{i\sigma}{\sqrt{k}}.
\end{equation}
The imaginary term restores the one missing covariance direction of the
balanced signs. It also makes the sum of the coordinates have constant
absolute value.

\begin{lemma}\label{a:lem:block}
The system in \eqref{a:eq:construction} is orthonormal and unimodular, and
\begin{equation}\label{a:eq:sum}
 \sum_{j=1}^k\phi_j=i\sigma\sqrt{k}.
\end{equation}
For any $a\in\C^k$ and $t\in\R$,
\begin{equation}\label{a:eq:directional}
 \E\exp\Big(t\Rea\sum_j a_j\phi_j\Big)
 \leq e^{t^2\norm{a}_2^2}.
\end{equation}
\end{lemma}
\begin{proof}
Pointwise, $|\phi_j|^2=\alpha_k^2+1/k=1$. Independence and zero means
eliminate the mixed terms in $\E\phi_i\overline{\phi_j}$. For $i\ne j$,
\[
 \E\phi_i\overline{\phi_j}
 =\frac{k-1}{k}\Big(-\frac1{k-1}\Big)+\frac1k=0.
\]
The diagonal equals one. Equation \eqref{a:eq:sum} follows from balancing.

Write $a_j=u_j+iv_j$. The real part of the sum is
\[
 \alpha_k\sum_j u_j\varepsilon_j
 -\frac{\sigma}{\sqrt{k}}\sum_jv_j.
\]
Lemma~\ref{a:lem:balanced}, independence, and $\cosh s\leq e^{s^2/2}$ give
\begin{align*}
 \E e^{t\Rea\sum_j a_j\phi_j}
 &\leq\exp\Big(t^2\alpha_k^2\sum_j(u_j-\bar u)^2
             +\frac{t^2}{2k}\Big(\sum_jv_j\Big)^2\Big)\\
 &\leq\exp\Big(t^2\sum_j(u_j^2+v_j^2)\Big).
\end{align*}
\end{proof}

\subsection{Independent blocks}

Take $B=2^k$ independent copies $(\varepsilon_b,\sigma_b)$ of the preceding
pair, and define $\phi_{b,j}$ by \eqref{a:eq:construction} in each block.
All functions have mean zero, so independence between blocks and
Lemma~\ref{a:lem:block} show that the full system is orthonormal.
Multiplying \eqref{a:eq:directional} over the independent blocks shows that,
if $Z=\sum_{b,j}a_{b,j}\phi_{b,j}$ and $A^2=\sum_{b,j}|a_{b,j}|^2$, then
\begin{equation}\label{a:eq:globalmgf}
 \E e^{t\Rea Z}\leq e^{t^2A^2},\qquad
 \E e^{t\Ima Z}\leq e^{t^2A^2}.
\end{equation}
The second inequality follows by replacing $a$ with $-ia$.

By \eqref{a:eq:globalmgf}, Lemma~\ref{t:lem:psi2} applies with
$\sigma_1^2=\sigma_2^2=2A^2$ and gives $\norm Z_{\psi_2}\leq4A$, with no
loss depending on $k$. The case $A=0$ is trivial. Thus the full system
satisfies $\psi_2(4)$.

Now let $e_b$ be the $b$th coordinate unit vector of $\ell^\infty_B$ and take
$x_{b,j}=e_b$. These are unit vectors; distinctness is not required in the
comparison problem. By \eqref{a:eq:sum}, pointwise,
\[
 \norm{\sum_{b,j}\phi_{b,j}x_{b,j}}_\infty
 =\max_{b\leq B}\left|\sum_{j=1}^k\phi_{b,j}\right|
 =\sqrt{k}.
\]
For independent signs $(r_{b,j})$ the analogous norm is
\[
 \max_{b\leq B}\left|\sum_{j=1}^k r_{b,j}\right|.
\]
In any given block all $k$ signs agree with probability $2^{1-k}$.
These events are independent between blocks. Consequently
\[
 \PP\left\{\max_{b\leq 2^k}\left|\sum_{j=1}^k r_{b,j}\right|=k\right\}
 =1-(1-2^{1-k})^{2^k}\geq1-e^{-2}.
\]
Hence the Rademacher average is at least $(1-e^{-2})k$.
This proves the finite assertion of Theorem~\ref{thm:averages}.
In terms of the number $n=k2^k$ of functions, the ratio of the two
averages is at least $(1-e^{-2})\sqrt k$, which is of order
$\sqrt{\log n}$.

\subsection{Real-valued and infinite versions}

\begin{corollary}\label{a:cor:real}
For every $\eta>0$, the reverse comparison also fails for real-valued
orthonormal systems uniformly bounded by $1+\eta$ and satisfying
$\psi_2(4)$.
\end{corollary}
\begin{proof}
Use instead
\[
 \widetilde\phi_{b,j}=\alpha_k\varepsilon_{b,j}
                         +\frac{\sigma_b}{\sqrt{k}}.
\]
The covariance computation is unchanged. The pointwise bound is
$\alpha_k+k^{-1/2}\leq1+k^{-1/2}$, and the block sum is
$\sigma_b\sqrt{k}$. For real coefficients $u_j$, Lemma~\ref{a:lem:balanced}
gives the more precise bound
\[
 \E e^{t\sum_j u_j\widetilde\phi_{b,j}}
 \leq\exp\Big(t^2\alpha_k^2\sum_j(u_j-\bar u)^2
                  +\frac{t^2k\bar u^2}{2}\Big)
 \leq e^{t^2\sum_j u_j^2}.
\]
Independence between blocks and Lemma~\ref{t:lem:psi2}, applied to the
sums with the real and imaginary parts of the coefficients, give
$\psi_2(4)$ also for complex coefficients.
Taking even $k\geq\eta^{-2}$ proves the result.
\end{proof}

\begin{corollary}\label{a:cor:infinite}
There is one infinite uniformly bounded orthonormal $\psi_2(4)$ system
whose averages are not equivalent to Rademacher averages, even with a
constant allowed to depend on the whole system. The testing Banach space
can be the single separable space $c_0$.
\end{corollary}
\begin{proof}
Choose even $k_m\to\infty$. For every $m$ take $2^{k_m}$ independent blocks
of size $k_m$, and make all these blocks independent on their countable
product probability space. The previous moment estimates apply to every
finitely supported coefficient sequence, with the same constant. The
system is orthonormal by the same covariance argument. Give $c_0$ one
coordinate per block. Testing only the blocks in stage $m$, with zero
coefficient vectors outside that stage, gives a ratio at least
$(1-e^{-2})\sqrt{k_m}\to\infty$. The unimodular construction gives uniform
bound one; the real version gives $1+\eta$ if all $k_m\geq\eta^{-2}$.
\end{proof}

\subsection{A partition into two Sidon systems}

\begin{proposition}\label{a:prop:two}
Each of the systems above, including the infinite ones, is a union of two
Sidon systems with lower Sidon constant at least $\sqrt2/\pi$ for complex
coefficients.
\end{proposition}
\begin{proof}
Write $k_b$ for the size of block $b$, and partition each block into its
first and last $k_b/2$ coordinates. Every
assignment of signs on either half extends to a balanced sign vector on
the whole block. Thus, on the first halves across any finite set of
blocks, the variables $\varepsilon_{b,j}$ attain every sign pattern.
For a linear combination of the corresponding $\phi_{b,j}$, conditional
expectation over the independent $\sigma_b$ gives
$\sum_{b,j}\alpha_{k_b}a_{b,j}\varepsilon_{b,j}$. Conditional expectation
is an $L^\infty$ contraction. Therefore
\begin{align*}
 \norm{\sum_{b,j}a_{b,j}\phi_{b,j}}_\infty
 &\geq\sup_{s_{b,j}\in\{-1,1\}}
           \left|\sum_{b,j}\alpha_{k_b}a_{b,j}s_{b,j}\right|\\
 &\geq\frac2\pi\sum_{b,j}\alpha_{k_b}|a_{b,j}|
 \geq\frac{\sqrt2}{\pi}\sum_{b,j}|a_{b,j}|.
\end{align*}
For the middle inequality, average over angles $\theta$ the quantity
$\sum_{b,j}|\Rea(e^{-i\theta}\alpha_{k_b}a_{b,j})|$ and choose the signs
to match these real parts. The same argument applies to the last halves,
and to the real-valued construction.
\end{proof}

The last proposition shows that failure of comparison of averages occurs
even for a union of two Sidon systems with uniformly controlled constants.

\subsection{Failure after finite partitions}
The stopped-sign construction gives a stronger obstruction if we allow
the uniform bound to be any fixed $M>1$. Independent repetition turns
its bounded scalar sums into a counterexample for maxima.

\begin{proposition}\label{a:prop:partition}
For every $M>1$, there is a real orthonormal $\psi_2(2M)$ sequence
$(\phi_j)$ bounded by $M$ with the following property. For every finite
partition of its indices and every $K<\infty$, one subset of the partition
supports finitely many vectors $x_j\in c_0$ such that
\[
 \E_r\norm{\sum_j r_jx_j}_{c_0}
 >K\E\norm{\sum_j\phi_jx_j}_{c_0}.
\]
\end{proposition}
\begin{proof}
For each integer $m\geq2$, put
\[
 D=m^4,\qquad
 H=\left\lceil\frac{m^2}{\sqrt{1-M^{-2}}}\right\rceil,
 \qquad L=m2^D.
\]
Take $L$ independent copies of the system in Lemma~\ref{t:thm:finite}
with $q=m$. Make all copies for all $m$ independent on their countable
product probability space. Since $1-D/H^2\geq M^{-2}$, the normalized
functions are bounded by $M$. Their centered exponential estimates
multiply across copies, so the full sequence is orthonormal and satisfies
$\psi_2(2M)$, as in the proof of Theorem~\ref{thm:partition}.

Fix a partition into $q$ subsets and take $m\geq q$. Apply the lemma
to each of the $L$ copies, using empty subsets to extend the partition
to $m$ subsets. It gives a set $B_\ell$ in one subset of the partition,
with
\[
 D/m\leq|B_\ell|\leq D,
 \qquad\norm{\sum_{v\in B_\ell}f_v}_\infty\leq H.
\]
At least $L/m=2^D$ copies choose the same subset of the partition.
Retain $d\geq2^D$ such copies. For $v\in B_\ell$ set
$x_v=\sqrt{p_v}e_\ell\in c_0$, and set all other coefficient vectors
equal to zero. Then, pointwise,
\[
 \norm{\sum_v\phi_vx_v}_{c_0}
 =\max_{1\leq\ell\leq d}\left|\sum_{v\in B_\ell}f_v\right|
 \leq H.
\]
In the Rademacher sum, the event that all signs on $B_\ell$ equal $1$
has probability $2^{-|B_\ell|}\geq2^{-D}$. These events are independent
across copies. With probability at least
$1-(1-2^{-D})^d\geq1-e^{-1}$, one of them occurs, and then the norm
is at least
\[
 \sum_{v\in B_\ell}\sqrt{p_v}\geq\frac{D}{mM}.
\]
Thus the ratio of the two averages is at least
$(1-e^{-1})D/(mMH)$, which tends to infinity as $m\to\infty$.
This proves the proposition. Since the partition is finite, one of its
subsets has this property for arbitrarily large $K$, so reverse
comparison fails on it. This completes the proof of
Theorem~\ref{thm:averages}.
\end{proof}

\section{Random Sidonicity and the three-fold tensor}\label{sec:cube}
We prove Theorem~\ref{thm:cube}. We work throughout with a finite system
$\{\phi_j\}_{j=1}^n$. All bounds will be independent of $n$.
The first step is to construct functions $h_j$ for which
$\int h_j\phi_j=1$. We do not require biorthogonality between the two
families. This weaker normalization follows directly from random Sidonicity.

\subsection{A diagonal dual family}
Let $\Sigma=\{-1,1\}^n$ with its uniform probability measure, and write
$r_j$ for the coordinate signs. Put
$E=\operatorname{span}\{\phi_1,\ldots,\phi_n\}\subset L^\infty(\mu)$.
Consider the functional
\[
 \Lambda\left(r\mapsto\sum_j a_jr_j\phi_j\right)=\sum_j a_j
\]
on the indicated subspace of $L^1(\Sigma;E)$. It is well-defined since
the functions $\phi_j$ are linearly independent. By \eqref{randomsidon},
its norm is at most $R$. Complex Hahn--Banach extends it to all of
$L^1(\Sigma;E)$ with the same bound. Since $\Sigma$ is finite, we can write
\[
 \Lambda(H)=\E_r\ell_r(H(r)),\qquad \ell_r\in E^*,\quad\norm{\ell_r}\leq R.
\]

Fix $\eta>0$ and write $A=R+\eta$. For each $r$, there is $v_r\in L^1(\mu)$
such that
\begin{equation}\label{dualrepresentative}
 \int v_r\phi\,d\mu=\ell_r(\phi)\quad(\phi\in E),
 \qquad \norm{v_r}_1\leq A.
\end{equation}
Here we use the bilinear pairing between $L^1$ and $L^\infty$.
To justify \eqref{dualrepresentative}, consider the restriction map
$L^1(\mu)\to E^*$. The image of its unit ball is convex and balanced,
and its polar is the unit ball of $E$. By the finite-dimensional bipolar
theorem, the closure of this image is the unit ball of $E^*$. The map
is therefore onto, since its range is a finite-dimensional subspace.
The induced quotient norm is the given norm on $E^*$, so each $\ell_r$
has representatives of norm at most $R+\eta$. The excess $\eta$ allows
for the possibility that the infimum defining the quotient norm is not
attained.

Define
\[
 u:L^1(\Sigma)\longrightarrow L^1(\mu),\qquad
 u(f)=\E_r f(r)v_r,\qquad h_j=u(r_j).
\]
Then $\norm u\leq A$, and
\begin{equation}\label{diagonaldual}
 \int h_j\phi_j\,d\mu
 =\E_r r_j\ell_r(\phi_j)=\Lambda(r_j\phi_j)=1.
\end{equation}
There is no conclusion about $\int h_i\phi_j$ when $i\ne j$.

\subsection{A polynomial estimate}
We will use Bernstein's inequality for algebraic polynomials:
if $p$ has degree at most $d$, then
\[
 |p'(0)|\leq2d\sup_{|t|\leq1/2}|p(t)|.
\]
This is the usual inequality on $[-1,1]$, rescaled; see
\cite{BE}. It holds for complex polynomials by taking
the real part after rotating $p'(0)$ to the positive real axis.

\begin{lemma}\label{polyextract}
Suppose $F(z)=\sum_{\ell\geq0}c_\ell z^\ell$ is a polynomial,
$F'(0)=1$, and $\sum_\ell|c_\ell|\leq B$. Then
\[
 \sup_{|t|\leq1/2}|F(t)|\geq\frac{c}{\log(2+B)}
\]
for an absolute $c>0$.
\end{lemma}
\begin{proof}
Put $d=\lceil8\log_2(2+B)\rceil$ and
$F_d(z)=\sum_{\ell=0}^d c_\ell z^\ell$.
On $[-1/2,1/2]$, the remainder has modulus at most $B2^{-d}$.
Bernstein's inequality gives
\[
 1=|F_d'(0)|
 \leq2d\left(\sup_{|t|\leq1/2}|F(t)|+B2^{-d}\right).
\]
The choice of $d$ gives $2dB2^{-d}\leq1/2$, so the supremum is at
least $1/(4d)$.
\end{proof}

\subsection{Riesz products and the third variable}
For $b=(b_j)\in[-1,1]^n$ and real $|z|\leq1$, define
\[
 W_z(b;r,r')=
 \frac12\left\{\prod_j(1+zb_jr_jr'_j)
                    -\prod_j(1-zb_jr_jr'_j)\right\}.
\]
Both products are nonnegative and have integral one. Thus
$\norm{W_z(b)}_1\leq1$.
For $c=(c_j)\in\C^n$ with $|c_j|\leq1$, put
\[
 K_z(c)=W_z(\Rea c)+iW_z(\Ima c).
\]
It satisfies $\norm{K_z(c)}_1\leq2$ for real $|z|\leq1$. If
$r_S=\prod_{j\in S}r_j$, its expansion is
\begin{equation}\label{kernelpoly}
 K_z(c;r,r')=
 \sum_{\substack{S\subseteq[n]\\ |S|\ \text{odd}}}
 z^{|S|}d_S(c)r_Sr'_S,\qquad
 d_S(c)=\prod_{j\in S}\Rea c_j+i\prod_{j\in S}\Ima c_j .
\end{equation}
In particular $|d_S(c)|\leq2$ and $d_{\{j\}}(c)=c_j$.

\begin{proof}[Proof of Theorem~\ref{thm:cube}]
Fix coefficients with $\sum_j|a_j|=1$, choose $|\theta_j|=1$ so that
$\theta_ja_j=|a_j|$, and write
\[
 P(s,t,t')=\sum_j a_j\phi_j(s)\phi_j(t)\phi_j(t'),\qquad
 c_j(s)=\theta_j\overline{\phi_j(s)}/M.
\]
Use the representatives $v_r$ from \eqref{dualrepresentative}, with
$A=R+\eta$, and define the polynomial
\begin{equation}\label{scalarpoly}
 F(z)=
 \int P(s,t,t')\,
       \E_{r,r'}K_z(c(s);r,r')v_r(t)v_{r'}(t')\,
       d\mu(s)d\mu(t)d\mu(t').
\end{equation}
The integrals are well defined: the sums are finite, $P$ is bounded,
and $\norm{v_r}_1\leq A$. Since $\norm{K_z(c(s))}_1\leq2$ for every $s$,
we have, for every real $|z|\leq1$,
\begin{equation}\label{polysup}
             |F(z)|\leq2A^2\norm P_\infty.
\end{equation}
By \eqref{kernelpoly} and the definition of $h_i$, the coefficient of
$z$ is
\[
 F'(0)=\frac1M\sum_{i,j}\theta_i a_j
       \left(\int\overline{\phi_i}\phi_j\,d\mu\right)
       \left(\int h_i\phi_j\,d\mu\right)^2
       =\frac1M.
\]
Orthogonality in $s$ removes the off-diagonal terms, and
\eqref{diagonaldual} evaluates the diagonal ones. This is why the
diagonal normalization suffices.

It remains to bound the sum of the absolute values of the coefficients
of $F$. Set
\[
 w_j(r)=\int v_r(t)\phi_j(t)\,d\mu(t),\qquad
 \widehat w_j(S)=\E_r w_j(r)r_S .
\]
Then $\norm{w_j}_\infty\leq AM$, so Parseval gives
$\sum_S|\widehat w_j(S)|^2\leq A^2M^2$.
Writing $F(z)=\sum_\ell C_\ell z^\ell$, expansion of
\eqref{scalarpoly} using \eqref{kernelpoly} yields
\[
 C_\ell=\sum_j a_j\int\phi_j(s)
       \sum_{|S|=\ell}d_S(c(s))\widehat w_j(S)^2\,d\mu(s)
 \quad(\ell\ \text{odd}),
\]
with all even coefficients zero. Since
$\int|\phi_j|\,d\mu\leq\norm{\phi_j}_2=1$,
\begin{equation}\label{polycoeff}
 \sum_\ell|C_\ell|
 \leq2\sum_j|a_j|\int|\phi_j|\sum_S|\widehat w_j(S)|^2\,d\mu
 \leq2A^2M^2.
\end{equation}
Apply Lemma~\ref{polyextract} to $MF$. Its derivative at zero is one
and its coefficient sum is at most $2A^2M^3$. Together with
\eqref{polysup}, this gives
\[
 1\lesssim MA^2\log(2+A^2M^3)\norm P_\infty.
\]
Letting $\eta$ decrease to zero proves \eqref{cubeconstant}.

To pass to higher powers, suppose the $k$-fold tensor has lower
Sidon constant $\gamma$. Fixing its last variable and then integrating,
\[
 \norm{\sum_j a_j\phi_j^{\otimes(k+1)}}_\infty
 \geq\gamma\sum_j|a_j|\int|\phi_j|\,d\mu
 \geq\frac{\gamma}{M}\sum_j|a_j|.
\]
Here $1=\int|\phi_j|^2\leq M\int|\phi_j|$.
Conversely, a Sidon tensor power is randomly Sidon, and
\cite[Theorem~1.4]{BL}, equivalently \cite[Remark~2.6]{P16},
then gives random Sidonicity of the original system.
\end{proof}

\begin{remark}\label{onepoint}
A direct evaluation of the polynomial gives a weaker bound without
Lemma~\ref{polyextract}. With $A=R+\eta$ as above, take
$z=1/(2AM^{3/2})$. Applying \eqref{randomsidon} to one coefficient gives
$RM\geq1$; since $M\geq1$, we have $0<z\leq1/2$. The polynomial is odd,
so \eqref{polycoeff} gives
\[
 |F(z)-z/M|\leq2A^2M^2z^3=\frac{z}{2M}.
\]
Combining this with \eqref{polysup}, we obtain
\[
 \norm P_\infty\geq\frac{z}{4MA^2}
 =\frac1{8A^3M^{5/2}}.
\]
Letting $\eta$ decrease to zero gives the conclusion of
Theorem~\ref{thm:cube} with constant $8R^3M^{5/2}$.
\end{remark}

\begin{remark}\label{biorthogonal}
The argument only needs a bounded biorthogonal family in the variable
$s$. More precisely, suppose
\[
 \int\overline{\chi_i}\phi_j\,d\mu=\delta_{ij},\qquad
 \sup_i\norm{\chi_i}_\infty\leq B,\qquad
 \sup_i\norm{\phi_i}_\infty\leq M.
\]
If $(\phi_j)$ is randomly Sidon with constant $R$, then
\[
 \sum_j|a_j|\lesssim BR^2\log(2+BR^2M^3)
             \norm{\sum_j a_j\phi_j^{\otimes3}}_\infty.
\]
Use $c_i(s)=\theta_i\overline{\chi_i(s)}/B$ in the proof.
Then $F'(0)=1/B$, while \eqref{polycoeff} becomes
$\sum_\ell|C_\ell|\leq2A^2M^3$ because
$\int|\phi_j|\leq M$. The same polynomial estimate applies to $BF$.
The higher powers follow from $\int|\phi_j|\geq1/B$.
This extends the three-factor conclusion to the setting of
\cite[Theorem~2.7]{P16}.
\end{remark}

\section{A randomly Sidon system whose square is not Sidon}\label{sec:square}
We give a direct proof of Theorem~\ref{thm:square}. The positive bounds for
higher powers in this example do not require Theorem~\ref{thm:cube}.

\subsection{A subset of the sign cube}
Let $G=\mathbb F_2^d$, $N=2^d$, and write
$\chi_\xi(g)=(-1)^{\xi\cdot g}$ for its real characters. Put
\[
 L_N=\sqrt{2N\log(8N)},\qquad
 A_N=\left\{x\in\{-1,1\}^{G}:
       \max_{\xi\in G}\left|\sum_gx_g\chi_\xi(g)\right|\leq L_N\right\}.
\]
We use three elementary properties of $A_N$. First, $A_N$ has density at
least $3/4$. For a uniform sign vector $x$, Hoeffding's inequality gives
\[
 \PP\left(\left|\sum_gx_g\chi_\xi(g)\right|>L_N\right)
 \leq2e^{-L_N^2/(2N)}.
\]
A union bound over the $N$ characters therefore gives
\begin{equation}\label{Adensity}
 p_N:=2^{-N}|A_N|\geq1-2Ne^{-L_N^2/(2N)}=\frac34.
\end{equation}

Second, the coordinate functions on $A_N$, with uniform probability measure,
are orthonormal. Multiplication by any character preserves $A_N$, since it
permutes the Walsh coefficients in its definition. If $g\ne h$, choose
$\eta\in G$ with $\chi_\eta(g)\chi_\eta(h)=-1$. The bijection
$x\mapsto x\chi_\eta$ changes the sign of $x_gx_h$, so
\begin{equation}\label{Aorthogonal}
 \E_{A_N}x_gx_h=\delta_{gh}.
\end{equation}

Third, coordinatewise products of two elements of $A_N$ fill the entire
sign cube. For any sign vector $z$, the sets $A_N$ and $zA_N$ both have
density greater than $1/2$, and hence intersect. Thus
\begin{equation}\label{Aproducts}
 A_NA_N=\{-1,1\}^{G},
 \qquad A_N^k=\{-1,1\}^{G}\quad(k\geq2).
\end{equation}

\subsection{The block system}
Let $T_N=A_N\sqcup G$, giving each component total mass one half, uniformly
within that component. For each $g\in G$, define two functions by
\[
 \begin{array}{c|cc}
   & f_g^+&f_g^-\\ \hline
 x\in A_N&x_g&x_g\\
 \xi\in G&\chi_\xi(g)&-\chi_\xi(g)
 \end{array}
\]
All $2N$ functions are real and unimodular. Equations
\eqref{Aorthogonal} and character orthogonality give
\[
 \langle f_g^+,f_h^+\rangle=\langle f_g^-,f_h^-\rangle=\delta_{gh},
 \qquad
 \langle f_g^+,f_h^-\rangle=\tfrac12\delta_{gh}-\tfrac12\delta_{gh}=0.
\]
Thus the full block is orthonormal.

For any real vector $v=(v_g)$, the density estimate implies
\begin{equation}\label{densityrandom}
 \E_r\sup_{x\in A_N}\left|\sum_gr_gv_gx_g\right|
 \geq p_N\sum_g|v_g|.
\end{equation}
Indeed $x_g=r_g\operatorname{sign}(v_g)$ is a uniform sign vector, with
any fixed convention at zero. With probability $p_N$ it lies in $A_N$,
and then the supremum equals the coefficient mass.

Let $a_g,b_g$ be real. If $r_g,s_g$ are independent signs, then the families
$r_g$ and $r_gs_g$ together form $2N$ independent signs. Restricting the
supremum to $A_N$ and applying \eqref{densityrandom} conditionally on $s$,
we obtain
\begin{align}
 \E_{r,s}\norm{\sum_g r_ga_gf_g^++r_gs_gb_gf_g^-}_\infty
 &\geq p_N\sum_g\E_s|a_g+s_gb_g|\notag\\
 &=p_N\sum_g\max\{|a_g|,|b_g|\}\notag\\
 &\geq\frac38\sum_g(|a_g|+|b_g|).\label{blockrandom}
\end{align}
The real random-Sidon constant is at most $8/3$. Since the functions are
real, the common-angle argument from the introduction gives complex
constant at most $4\pi/3$.

\subsection{Tensor powers}
Consider
\[
 P_N(t,u)=\sum_g\bigl(f_g^+(t)f_g^+(u)-f_g^-(t)f_g^-(u)\bigr).
\]
Its coefficient mass is $2N$. On $A_N\times A_N$ and $G\times G$ it
vanishes. On a mixed pair it equals
\[
 P_N(x,\xi)=2\sum_gx_g\chi_\xi(g).
\]
Therefore
\begin{equation}\label{squareobstruction}
 \norm{P_N}_\infty\leq2L_N,
 \qquad \frac{2N}{\norm{P_N}_\infty}
 \geq\sqrt{\frac{N}{2\log(8N)}}.
\end{equation}
Thus the lower Sidon constants of the squares tend to zero as
$N\to\infty$, while the random-Sidon constants remain bounded.
This loss is nearly the largest possible for $2N$ functions. Indeed, the
squares $f_g^\pm\otimes f_g^\pm$ are orthonormal, so the ratio of
coefficient mass to supremum norm of any linear combination of them is
at most $\sqrt{2N}$. The lower bound in \eqref{squareobstruction} is
within the factor $2\sqrt{\log(8N)}$ of this.

Fix $k\geq3$ and real coefficients $a_g,b_g$. Let
\[
 Q=\sum_ga_g(f_g^+)^{\otimes k}+b_g(f_g^-)^{\otimes k}.
\]
Taking all variables in $A_N$ and using \eqref{Aproducts} gives
$\norm Q_\infty\geq\sum_g|a_g+b_g|$.
Taking one variable to be the trivial character in $G$ and the remaining
$k-1$ variables in $A_N$ gives
$\norm Q_\infty\geq\sum_g|a_g-b_g|$.
It follows that
\begin{equation}\label{blockhigher}
 \norm Q_\infty
 \geq\frac12\sum_g\bigl(|a_g+b_g|+|a_g-b_g|\bigr)
 \geq\frac12\sum_g(|a_g|+|b_g|).
\end{equation}
This proves the asserted real bound, uniformly in both $N$ and $k\geq3$.
The complex bound $\pi$ follows from the same common-angle argument.

\subsection{A single infinite system}
Choose $N_\ell\to\infty$ through powers of two and form the product
\[
 \Omega=\prod_{\ell\geq1}\bigl(\{-1,1\}\times T_{N_\ell}\bigr).
\]
Write $\sigma_\ell$ for the extra independent sign in the $\ell$th factor,
and put
\[
 \phi_{\ell,g}^{\pm}=\sigma_\ell f_{N_\ell,g}^{\pm}(t_\ell).
\]
The additional sign makes each function mean zero. Orthogonality within a
block is unchanged, and orthogonality between blocks follows by independence.
The whole sequence is real and unimodular.

For finitely many real block polynomials $F_\ell$, one has the exact identity
\begin{equation}\label{additiveblocks}
 \norm{\sum_\ell\sigma_\ell F_\ell(t_\ell)}_\infty
 =\sum_\ell\norm{F_\ell}_\infty.
\end{equation}
The upper bound is the triangle inequality. For the lower bound, choose
a maximizing point in each finite block and choose the sign $\sigma_\ell$
to make its value nonnegative. These choices specify a positive-measure
cylinder in the product space.

Applying \eqref{additiveblocks} after coefficient randomization proves the
real random-Sidon bound $8/3$ for the infinite system. On $\Omega^k$, the
products of the $k$ copies of each $\sigma_\ell$ can likewise be chosen
independently across blocks. Equation \eqref{blockhigher} therefore proves
the real higher-tensor bound $2$. The common-angle argument gives the
stated complex constants. Finally, a witness supported on a single block
retains the bound \eqref{squareobstruction}; the additional signs only
multiply it by a number of absolute value one. No finite square-Sidon
constant can hold. This proves Theorem~\ref{thm:square}.

\section{Further questions}\label{sec:questions}
We record four questions left open by the preceding results.

\subsection{Dependence on the discarded proportion}
The lower constant in Theorem~\ref{thm:large} is exponentially small in
$1/\varepsilon$. The balanced-sign example gives a linear upper obstruction.
Indeed, in a single block of size $k$ from Section~\ref{sec:averages}, let
$A$ contain $m>k/2$ indices. Every balanced sign vector satisfies
$|\sum_{j\in A}\varepsilon_j|\leq k-m$, with equality attainable. Thus
\[
 \frac{\norm{\sum_{j\in A}\phi_j}_\infty}{m}
 =\frac{\sqrt{(1-1/k)(k-m)^2+m^2/k}}{m}.
\]
For $m\geq(1-\varepsilon)k$ and $\varepsilon<1/2$, this is at most
$\varepsilon/(1-\varepsilon)+k^{-1/2}$. In particular, a uniform guarantee
in Theorem~\ref{thm:large} cannot have better than linear order in
$\varepsilon$, even with $M=1$ and $C=4$.

\begin{question}
Can one take $\gamma(M,C,\varepsilon)\geq c(M,C)\varepsilon$ in
Theorem~\ref{thm:large}? More generally, can the exponential dependence
on $1/\varepsilon$ be replaced by a polynomial dependence?
\end{question}

\subsection{The number of Sidon subsets}
Fix $M$, $C$, and $0<\beta\leq\gamma(M,C,1/2)$.
Repeated application of Theorem~\ref{thm:large} with $\varepsilon=1/2$
partitions an $n$-element system into $O(\log(n+1))$ Sidon subsets with
lower constant $\beta$.
The tree construction gives a quantitative obstruction in the other
direction.

\begin{proposition}\label{quantpartition}
Fix $\beta>0$. For arbitrarily large $n$, there is an $n$-element
orthonormal $\psi_2(\sqrt8)$ system bounded by $\sqrt2$ for which every
partition into Sidon systems of lower constant at least $\beta$ requires
at least
\[
 c_\beta\sqrt{\frac{\log n}{\log\log n}}
\]
subsets.
\end{proposition}
\begin{proof}
For each integer $q\geq2$, choose $D=\lceil C_\beta q^2\rceil$ and
$H=\lceil\sqrt{2D}\rceil$. Lemma~\ref{t:thm:finite} gives
$\delta\geq1/2$ and an orthonormal system bounded by $\sqrt2$, which
satisfies $\psi_2(\sqrt8)$ by \eqref{t:eq:orlicz}. As in the proof of
Theorem~\ref{thm:partition}, every partition into $q$ subsets has a
subset supporting a sum with norm to coefficient-mass ratio at most
$\sqrt2 qH/D$. Choosing $C_\beta$ sufficiently large makes this ratio
less than $\beta$, so more than $q$ subsets are required.
The number of functions is
\[
 n=1+q+\cdots+q^{D-1}.
\]
Thus $\log n\leq C'_\beta q^2\log q$, whereas
$\log\log n\geq\log q$ for large $q$. It follows that
$\sqrt{\log n/\log\log n}\leq C''_\beta q$, proving the result.
\end{proof}

\begin{question}
What is the optimal growth in $n$ of the number of Sidon subsets required
when the uniform bound, subgaussian constant, and lower Sidon constant
of each subset are fixed?
\end{question}

\subsection{Unimodular systems}
Theorem~\ref{thm:partition} holds with every prescribed uniform bound
$M>1$, but the construction uses functions which vanish. It does not
give a unimodular example.

\begin{question}
Is every unimodular subgaussian orthonormal system a finite union of
Sidon systems? What if the functions are real and take only the values
$-1$ and $1$?
\end{question}

For a real martingale-difference sequence, the latter condition forces
independence of the signs: conditional mean zero fixes each conditional
probability at one half. Thus the stopping construction cannot reach
this endpoint while keeping its martingale-difference form.

\subsection{The constant in the cube theorem}
For fixed $M$, the bound in \eqref{cubeconstant} is of order
$R^2\log(2+R)$, improving the cubic dependence in Remark~\ref{onepoint}.
The logarithmic loss in Lemma~\ref{polyextract} has the correct order
for general polynomials, even odd ones. To see this, let $d$ be odd,
let $T_d$ be the Chebyshev polynomial defined by
$T_d(\cos\theta)=\cos(d\theta)$, and put
\[
 F_d(z)=\frac{(-1)^{(d-1)/2}}{2d}T_d(2z)=\sum_jc_jz^j.
\]
Then
\[
 F_d'(0)=1,\qquad
 \sup_{|t|\leq1/2}|F_d(t)|=\frac1{2d}.
\]
The coefficients of $T_d$ alternate in sign, so its terms have the same
phase at $2i$. Consequently
\[
 B_d:=\sum_j|c_j|=\frac{|T_d(2i)|}{2d}
 =\frac{(2+\sqrt5)^d-(2+\sqrt5)^{-d}}{4d}.
\]
Thus $\log(2+B_d)$ is comparable to $d$, proving the sharpness of the
polynomial estimate. To remove the logarithm by this approach, one must
use further properties of the particular polynomial in \eqref{scalarpoly}.

\begin{question}
Is the logarithm in \eqref{cubeconstant} necessary? What is the optimal
power of $R$?
\end{question}

\end{document}